\documentclass[11pt]{article}
\usepackage{amsmath,amsthm,amssymb}

\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Courant-sharp planar Dirichlet eigenfunctions with only closed nodal curves at every index}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\eps}{\varepsilon}
\newcommand{\HH}{H^1}
\newcommand{\HO}{H^1_0}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\dom}{\Omega}
\newcommand{\Cl}{\overline}
\title{Courant-sharp planar Dirichlet eigenfunctions\\with only closed nodal curves at every index}
\author{}
\date{}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\begin{document}
\maketitle
\begin{abstract}
For each $k\ge 2$ we construct a bounded connected planar domain with
real-analytic boundary and exactly $k-1$ holes. Its $k$th Dirichlet
eigenvalue is simple, and its interior nodal set consists of $k-1$
disjoint regular Jordan curves, each surrounding a different hole.
The eigenfunction has $k$ nodal domains. Starting from a doubly connected
example of Freitas and Leylekian, we join congruent chambers to a small
central region. A variational argument gives the exact index and
simplicity without estimating the splitting of a cluster. The conclusions
persist under small shape changes and for sufficiently large positive
Robin coefficients.
\end{abstract}

\section{Statement and prior work}

We count eigenvalues of $-\Delta$ from $1$, with multiplicity. A hole is a
bounded component of $\R^2\smallsetminus\dom$. The nodal set means
$Z(u)=\{x\in\dom:u(x)=0\}$, and a nodal domain is a component of
$\dom\smallsetminus Z(u)$. All eigenfunctions under discussion are real.

\begin{theorem}\label{main}
For every integer $k\ge 2$ there is a bounded connected planar domain
$\dom$ with real-analytic boundary and exactly $m=k-1$ holes such that
\[
    \lambda_{k-1}(\dom)<\lambda_k(\dom)<\lambda_{k+1}(\dom).
\]
For every nonzero $k$th Dirichlet eigenfunction $u$, the set $Z(u)$ is
compactly contained in $\dom$ and consists of $m$ regular real-analytic
simple closed curves. Their bounded Jordan interiors are pairwise disjoint
and each contains exactly one hole. The eigenfunction is Courant-sharp,
with exactly $k$ nodal domains. For $m\ge 2$ one can impose invariance of
$\dom$ under the dihedral group generated by a rotation through $2\pi/m$
and a reflection in a line through the rotation centre.
\end{theorem}

The domain depends on $k$. Freitas and Leylekian \cite{FL} give the
one-hole seed at index two. Levitin and Yagudin \cite[Conjecture~4.3]{LY}
conjectured that not all nodal lines of a simple third eigenfunction are closed. Deng \cite[Theorem~1.2]{Deng}
already gives a negative answer with two interior loops, using a reflected
pair of the six-hole chambers of Dahne, G\'omez-Serrano and Hou \cite{DGH}.
Deng's Propositions~4.2 and~4.3 use thin-neck convergence, and
Theorem~6.1 controls the nodal topology. Here we use the same basic
principle of preserving interior sign information. We use one
chamber for each of the desired closed curves. The main steps are a small junction with a
uniform transverse estimate, an exact dimension count at the second
mixed eigenvalue, and a local argument with regular nodal curves. The
proof uses the analytic construction of \cite{FL} and does not require
a numerical eigenvalue certificate.

\section{The chamber and its thin extension}

\paragraph{Input from Freitas and Leylekian.}
By \cite[Remark~1.3, Definition~2.1, Theorem~2.2, Proposition~2.4 and
Remarks~2.3 and~2.5]{FL}, we may fix a smooth bounded doubly connected
domain $A$ symmetric in the horizontal axis. Its Dirichlet eigenvalues
satisfy $a_1<a_2<a_3$. A normalized second eigenfunction $\phi$ has a
single interior Jordan curve $\Gamma\Subset A$ as its zero set and
$\Gamma$ surrounds the hole. More precisely, their sliding-handle family
has a sign change on a horizontal segment, and the odd number of changes
on the specified axial component puts the two boundary components on
opposite sides of the closed nodal curve. For the parity assertion in Remark~2.5 one can also use the endpoint
signs. The limiting odd second mode in their Lemma~4.1 has a fixed sign
on each open half by Courant's theorem. The signs on opposite halves
are opposite. At their axial endpoints $W,E$ the normal derivatives
are nonzero by the Hopf lemma. The domains agree near the closed
segment, so the local boundary estimates used in the proof of their
Proposition~2.4 give $C^1$ convergence there up to sign. Thus the
two signs just inside the endpoints remain opposite for a sufficiently
thin handle. Simplicity and the nonzero
restriction to the symmetry axis imply that $\phi$ is even in $y$.
The curve is regular. Indeed, at a zero of vanishing order $j$ the first
nonzero Taylor term is a homogeneous harmonic polynomial of degree $j$.
In polar coordinates, after division by $r^j$, its $2j$ simple angular
zeros give $2j$ local half-arcs by the implicit function theorem.
Analyticity and the Jordan property force $j=1$.

For $m=1$ the seed already gives the smooth version of the theorem.
Assume $m\ge 2$ and put
\[
  \theta=\frac{\pi}{m},\qquad c=\cot\theta,\qquad
  S=\{(x,y)\in\R^2:x>c|y|\}.
\]
Translate $A$ far enough to the right so that $\Cl A\subset S$.
Let $(L,0)$ be the leftmost point of $\Cl A$ on the axis.
It lies on the outer boundary since the ray to its left is exterior.
The tangent there is vertical. A horizontal tangent would give a
local graph $y=h(x)$ fixed by reflection, incompatible with reflection
preserving its interior side. Hence the tangent is vertical and the boundary near $(L,0)$ is a
smooth even graph $x=g(y)$ with $g(0)=L>0$, and the domain is to its
right. Compactness away from $(L,0)$ along the axial segment from $0$
to $L$ ensures that for all sufficiently small $\eps>0$ the open strip
\[
     T_\eps=\{(x,y): |y|<\eps,\ c|y|<x<g(y)\}
\]
is exterior to $A$. Its closure meets $\Cl A$ exactly along the closed
attachment arc. Write $H_\eps$ for $A$ joined to $T_\eps$ across the
open arc $\{(g(y),y):|y|<\eps\}$. On the two radial cuts
$x=c|y|$, $0<|y|<\eps$, use Neumann conditions. Use Dirichlet conditions
on the rest of the boundary. For $m=2$ these cuts are the two halves of
one segment. Endpoints have no bearing on the trace conditions.

Let $V_\eps\subset\HH(H_\eps)$ be the space with zero trace on the
Dirichlet part and $\nu_j(\eps)$ the eigenvalues of its gradient
energy, with the usual $L^2$ norm. The pieces are bounded Lipschitz
domains. The form realization has compact resolvent.

\begin{lemma}\label{thin}
For a constant independent of small $\eps$ and all $v\in V_\eps$,
\[
   \int_{T_\eps}|v|^2
          \le C\eps^2\int_{T_\eps}|\nabla v|^2.
\]
For fixed $j$, $\nu_j(\eps)\to a_j$. For small $\eps$ the second mixed
eigenvalue is simple and a normalized second eigenfunction $v_\eps$
can be chosen even in $y$ with $v_\eps\to\phi$ in $C^1$ on every
compact subset of $A$.
\end{lemma}

\begin{proof}
Set $b=c+1$. The piece $x<b\eps$ of the strip is the dilation by $\eps$
of the fixed Lipschitz polygon
\[
          P=\{(X,Y): |Y|<1,\ c|Y|<X<b\}.
\]
The two horizontal sides of length one carry zero trace. The Poincar\'e
inequality on $P$ with that trace condition follows by compactness, since
a limiting constant with zero trace there vanishes. Dilation gives the
claimed estimate on this piece. The other piece is the image of
$(0,1)\times(-\eps,\eps)$ under
\[
    (s,y)\longmapsto\big(b\eps+s(g(y)-b\eps),y\big).
\]
The map and its inverse have uniformly bounded first derivatives,
since $g(y)-b\eps$ stays bounded above and bounded away from zero.
Apply the one-dimensional Dirichlet inequality in $y$ and change
variables. This also proves the estimate near the curved attachment.

Zero extension from $\HO(A)$ and the min--max principle give
$\nu_j(\eps)\le a_j$. Along a sequence tending to zero realizing the
lower limit for $\nu_j$, take orthonormal mixed eigenfunctions for
the first $j$ eigenvalues. On $A$ they are bounded in $\HH$.
After passing to a subsequence they converge weakly in $\HH(A)$ and
strongly in $L^2(A)$. The strip estimate gives orthonormal limits.
The trace on every closed boundary subarc away from $(L,0)$ vanishes
eventually, hence the weak limit has trace zero almost everywhere
on $\partial A$. Each limit belongs to $\HO(A)$. Lower semicontinuity
applied to every linear combination bounds the maximum Rayleigh quotient
on their span by $\liminf_{\eps\to0}\nu_j(\eps)$. Min--max on $A$ gives
the reverse inequality.

The gaps at $a_2$ imply simplicity of $\nu_2(\eps)$ for small $\eps$.
Testing against compactly supported smooth functions in $A$ identifies
any limit of its normalized eigenfunctions as $\phi$ up to sign.
Choose the sign by positive inner product on $A$ with $\phi$. The
convergence then holds for the whole family. Interior elliptic estimates
for $-\Delta v_\eps=\nu_2(\eps)v_\eps$ give uniform local Sobolev bounds
of every order, hence local $C^1$ convergence. Reflection preserves the
mixed problem. An odd eigenfunction would be orthogonal to $\phi$ on
$A$, so simplicity forces evenness.
\end{proof}

\section{The spectral index after gluing}

Let $R$ be rotation through $2\theta$ about $0$, and set
\[
  \dom_\eps=\operatorname{int}\left(
     \bigcup_{i=0}^{m-1}R^i\Cl{H_\eps}\right).
\]
The radial cuts have now become interior interfaces, and $0$ is an
interior point. More explicitly, rotate and glue the polygons $\eps P$
from the proof of Lemma~\ref{thin}. Their union with the seams filled
is a topological disk. In each sector, along an angle $\alpha$ relative
to its axis, $|\alpha|\le\theta$, the radial extent is
\[
      \eps\min\left\{\frac{b}{\cos\alpha},
                                \frac{1}{|\sin\alpha|}\right\}
\]
with a zero denominator interpreted as infinity. This positive
continuous function agrees across the cuts. The remaining strips attach
to distinct sides of the disk and end at disjoint annular chambers.
Each attachment glues along an arc of the outer boundary. Thus
$\dom_\eps$ has a single outer boundary and exactly the $m$ original
holes. Its boundary is piecewise smooth with finitely many corners of
angles strictly between $0$ and $2\pi$ (straight angles can be ignored).
In particular it is a bounded connected Lipschitz domain.

\begin{lemma}\label{glue}
For small $\eps$ the Dirichlet spectrum on $\dom_\eps$ satisfies
\[
     \lambda_m<\lambda_{m+1}=\nu_2(\eps)<\lambda_{m+2}.
\]
A corresponding eigenfunction restricts on $R^i H_\eps$ to
$v_\eps\circ R^{-i}$ for every $i$.
\end{lemma}
\begin{proof}
Write $\nu=\nu_2(\eps)$ and take $\eps$ so small that $a_1<\nu$.
The proposed pieces have matching traces by evenness across the
chamber axis. Indeed, the two local polar angles of an interface
are $\theta$ and $-\theta$ at the same radius. Sobolev gluing gives
a function $u\in\HO(\dom_\eps)$. Equivalently, the interface terms
cancel in the distributional first derivatives of the piecewise
function. The junction point contributes no boundary integral.
Restrict a global test function in $\HO(\dom_\eps)$ to each sector.
These restrictions are admissible mixed test functions. Summing the
mixed weak equations shows that $u$ is a Dirichlet eigenfunction
at $\nu$.

The first Dirichlet eigenfunctions of the $m$ copies of $A$, extended
by zero, give an $m$-dimensional trial space of quotient $a_1<\nu$.
Conversely, impose on a global function the $m$ linear conditions that
its restrictions be orthogonal to the respective first mixed modes.
On this subspace the Rayleigh quotient is at least $\nu$ by summing
the sector inequalities. Hence exactly $m$ eigenvalues lie strictly
below $\nu$.

For simplicity, let $E$ be the global spectral subspace of eigenvalues
at most $\nu$ and let $r$ be the multiplicity at $\nu$. The subspace
$F\subset E$ satisfying the $m$ conditions has dimension at least $r$.
Every nonzero member of $F$ has quotient exactly $\nu$, so it is
a global eigenfunction at $\nu$. Equality must also hold on every
sector with nonzero restriction. By simplicity on the sector, each
restriction is a scalar multiple of the prescribed second mixed mode.
Taking the coefficient on the first sector gives an injective linear
map $F\to\R$, since a global eigenfunction vanishing on one open
sector vanishes everywhere by interior analyticity and connectedness.
Thus $1\le r\le\dim F\le1$.
\end{proof}

\section{Nodal topology and regularization}

\begin{lemma}\label{loops}
Suppose a real Dirichlet or smooth Robin eigenfunction at a simple
index $m+1$ on a bounded connected Lipschitz planar domain has $m$
regular nodal Jordan curves compactly in the domain, with pairwise
disjoint bounded interiors. Then these curves exhaust its interior
zero set and the function has exactly $m+1$ nodal domains.
Moreover, the presence of such curves persists under sufficiently
small $C^1$ changes of the function in fixed collars of the curves.
\end{lemma}
\begin{proof}
Removing the curves leaves at least $m+1$ connected components
by Jordan separation. Each of the $m$ interiors contains a one-sided
collar and the common exterior contains an outer collar. Each component
contains a nonzero value by unique continuation. If a component contained
an additional zero, that zero would have both signs arbitrarily near it
by the harmonic leading term argument above. The component would
then contain at least two nodal domains. This contradicts Courant's
bound of $m+1$. Here the usual variational proof of that bound applies
to either boundary condition. For clarity, on any
nodal domain $D$ the function $w_D=u\mathbf 1_D$ belongs to $\HH(\dom)$
with gradient $\mathbf 1_D\nabla u$. On almost every coordinate line
inside a compact rectangle in $\dom$, this follows by keeping just the
intervals in $D$, since $u$ vanishes at their interior endpoints.
The fundamental theorem on those intervals and summability of the
integrals of the derivative give absolute continuity. The resulting
weak derivatives are square integrable on $\dom$. Traces preserve
absolute values and minima, so $|w_D|\le|u|$ implies the Dirichlet
trace condition when imposed. Also $|w_D|\wedge |u-w_D|=0$ gives
disjoint traces in the Robin case. Testing against $w_D$ therefore
gives the same quotient on each restriction. Distinct restrictions are orthogonal for
both the mass and energy forms, so $m+2$ restrictions would contradict
the upper spectral gap.

For persistence, take disjoint closed tubular collars in the domain.
Choose the signed normal coordinate on each so that the normal
derivative is strictly positive throughout a sufficiently thin collar.
The two edge values have opposite signs uniformly in the longitudinal
coordinate. Both properties survive a small $C^1$ change. Each normal
interval then has exactly one zero, with nonzero derivative. The
implicit function theorem gives a regular graph over each old curve.
The new loops are isotopic to the original ones within the collars.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
For $m\ge2$, fix disjoint collars of the $m$ copies of $\Gamma$ inside
their chambers. Each curve encloses its own hole and their bounded
interiors are disjoint since each lies inside the corresponding convex
sector. Lemmas~\ref{thin} and~\ref{glue} give the local convergence in
these collars. Applying the persistence statement to the chamber
functions and the count in Lemma~\ref{loops} to the global function gives
the full nodal assertion for $\dom_\eps$. Interior analyticity and the
regularity of the zeros make the curves real analytic.

Fix such an $\eps$. First round the corners from inside to obtain
smooth domains $\dom_j\subset\dom_\eps$ of the same topology containing
each compact subset of $\dom_\eps$ eventually. To see this, use
disjoint corner charts away from the fixed nodal collars, writing the domain locally above a Lipschitz graph
$h$, smooth off the vertex. Mollify at scale $\delta$ with a smooth
even nonnegative kernel supported in $[-\delta,\delta]$, of integral
one, and add $(1+\operatorname{Lip} h)\delta$ to the result. This
lies above $h$. Blend it with $h$ using a smooth cutoff identically
one near the vertex and supported strictly within the chart. The
new graph is smooth, moves by $O(\delta)$, and agrees with the old
one near the ends of the chart. Let $\delta$ tend to zero. This
procedure can be made equivariant by treating each orbit of corners
alike, using a chart axis along the interior bisector and an even
cutoff at any reflection-fixed corner.

For every fixed index, Dirichlet eigenvalues on $\dom_j$ converge
to those on $\dom_\eps$. Domain monotonicity gives one inequality.
Approximation by finite-dimensional spaces of compactly supported
smooth functions gives the other by min--max. Hence the gap on both
sides of $\lambda_k$ persists. Normalized eigenfunctions extended by
zero are bounded in $\HO(\dom_\eps)$. Rellich compactness and the weak
equation against every compactly supported smooth test function identify
their $L^2$ limit up to sign. As in Lemma~\ref{thin}, the convergence
is locally $C^1$ after choosing signs. Lemma~\ref{loops} now gives
the nodal assertion on a smooth domain. This is also the point at
which the smooth seed can be used directly for $m=1$.

For completeness, the conclusion persists for any smooth domains
obtained by ambient diffeomorphisms converging to the identity in
$C^1$ near the closed smooth domain. Pullback to that fixed domain
gives the Dirichlet forms and mass forms
\[
 \int |(D\Phi)^{-T}\nabla v|^2\,|\det D\Phi|,
 \qquad
 \int |v|^2\,|\det D\Phi|.
\]
The coefficients converge uniformly to the original ones, giving
eigenvalue convergence by min--max. Compactness of the pullbacks
and passage to the weak limit identify the simple mode. On interior
compact sets the original functions in physical coordinates converge
to that same limit in $L^2$ by change of variables and continuity of
the limiting eigenfunction there. Interior estimates give $C^1$
convergence on the collars, so the preceding argument applies.

Parametrize the smooth boundary components periodically by normalized
arclength and approximate the parametrizations by their Fourier partial
sums. These converge in $C^2$ and are real analytic. They remain
disjoint embedded curves for sufficiently large cutoff. With one
common cutoff the symmetries persist, since two parametrizations
related by an isometry agree up to a shift and possibly a reversal
of the circular parameter. In disjoint normal collars avoiding the nodal collars, the approximating
curves are small $C^1$ normal graphs, by projection onto the old
curves. Extending their normal displacements with a fixed transverse
cutoff produces ambient diffeomorphisms as above. The analytic domains
therefore satisfy all the assertions.
\end{proof}

\begin{corollary}\label{robin}
On each analytic domain given by Theorem~\ref{main} there exists
$B<\infty$ such that the same simplicity and interior nodal conclusions
hold at index $k$ under
$\partial_{\mathbf n}u+\beta u=0$ for every smooth boundary coefficient
$\beta\ge B$. In particular, for each prescribed constant $\beta>0$ and
each index $k\ge 2$ the conclusion holds on some real-analytic domain
with $k-1$ holes.
\end{corollary}
\begin{proof}
For any sequence with $\min_{\partial\dom}\beta_j\to+\infty$, consider
the forms
\[
       q_j(v)=\int_\dom|\nabla v|^2+
                   \int_{\partial\dom}\beta_j|\tr v|^2,\qquad
       v\in\HH(\dom).
\]
The Dirichlet values are upper bounds by restriction to $\HO(\dom)$.
For any fixed number of first normalized modes their gradients are
bounded in $L^2$ and their traces tend to zero in $L^2(\partial\dom)$.
The compactness and min--max argument of Lemma~\ref{thin} now gives
convergence to the Dirichlet eigenvalues. The two gaps persist, and
the $k$th mode converges locally in $C^1$ up to sign. Lemma~\ref{loops}
proves the claim. This works for every such sequence, which gives a
uniform lower threshold. Under the dilation $x\mapsto sx$, the problem
with constant coefficient $\beta$ on $s\dom$ pulls back to the
problem with coefficient $s\beta$ on $\dom$. Choose $s$ sufficiently
large.
\end{proof}

\paragraph{Scope.}
Kennedy \cite[Theorem~1.1]{Kennedy} treats the second Robin mode with
prescribed positive coefficient and area, including a compactly contained
nodal domain. Here each loop surrounds a hole, and dilation changes
the area. We make no claim of optimality of the hole count among all
possible arrangements of closed curves. The only special existence
input is the sliding-handle example of \cite{FL}, including its
enclosure property. Dropping that property would retain the count of
regular loops but would no longer identify the hole inside each one.
The comparisons here concern the results cited above; the construction does
not settle the simply connected case.

\noindent AI tools used: ChatGPT

\begin{thebibliography}{9}
\raggedright
\bibitem{DGH}
J. Dahne, J. G\'omez-Serrano and K. Hou,
\emph{A counterexample to Payne's nodal line conjecture with few holes},
Commun. Nonlinear Sci. Numer. Simul. \textbf{103} (2021), 105957.
Theorem~1.2.
\href{https://arxiv.org/abs/2103.02276v1}{arXiv 2103.02276v1}.

\bibitem{Deng}
Z. Deng, \emph{A counterexample to the closed nodal-line conjecture
for the third eigenfunction of the planar Dirichlet Laplacian},
27 August 2026.
\href{https://arxiv.org/abs/2608.27535v1}{arXiv 2608.27535v1}.

\bibitem{FL}
P. Freitas and R. Leylekian, \emph{Payne's nodal line conjecture
fails on doubly-connected planar domains}, 28 October 2025.
\href{https://arxiv.org/pdf/2510.24436v1}{arXiv 2510.24436v1},
especially pp.~5--6 and 10--11.

\bibitem{Kennedy}
J. B. Kennedy, \emph{The nodal line of the second eigenfunction of the
Robin Laplacian in $\R^2$ can be closed}, 24 September 2010.
\href{https://arxiv.org/abs/1009.4768v1}{arXiv 1009.4768v1}.

\bibitem{LY}
M. Levitin and R. Yagudin, \emph{Range of the first three eigenvalues
of the planar Dirichlet Laplacian}, LMS J. Comput. Math. \textbf{6}
(2003), 1--17, Conjecture~4.3.
\href{https://doi.org/10.1112/S1461157000000346}{DOI 10.1112/S1461157000000346}.
\end{thebibliography}
\end{document}